\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=29mm,top=27mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{xcolor,fancyhdr,tikz}
\definecolor{ink}{RGB}{20,51,74}
\definecolor{link}{RGB}{0,83,104}
\usepackage[colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
 pdftitle={Sharp parameter rectangles for stable mixtures of Jacobi polynomials}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\ii}{\mathrm i}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\dd}{\mathrm d}
\newcommand{\ap}{a_{\mathrm{ph}}}
\newcommand{\aend}{a_{\mathrm{end}}}
\newcommand{\E}{\mathbb E}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\byline}{Mingon Kim}
\newcommand{\reviewline}{\par\vspace{3pt}{\small\href{https://orcid.org/0009-0004-3573-9929}{ORCID 0009-0004-3573-9929}\quad\textperiodcentered\quad\href{https://mingon.web.app/}{mingon.web.app}}}
\newcommand{\contact}{}

\hypersetup{pdfauthor={Mingon Kim},pdfsubject={Hurwitz stability and interlacing}}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Sharp parameter rectangles for stable\\[4pt]
mixtures of Jacobi polynomials}\par\vspace{9pt}
{\large\byline}\reviewline
\end{center}
\begin{abstract}
We study convex combinations of Jacobi polynomials
\(P_n^{(n+a+\lambda,-n-a)}\) of the same degree on parameter
rectangles in \(a>0,\ \lambda>-2\). We prove that every such
combination has all its zeros in the open left half-plane,
uniformly in \(n\ge2\) and in the position of the rectangle, if
and only if its side lengths are at most \(2\) in \(a\) and
\(4\) in \(\lambda\). At fixed degree, for any rectangle containing at least two
points, a polynomial of degree \(n-1\) formed from opposite corners
decides stability of the entire convex hull. We prove monotonicity of the
argument on the imaginary axis in each parameter and derive a
positive expansion at the limiting side lengths. Two ratio limits yield counterexamples beyond either
bound and give a sharp interval of length four for mixtures of
generalized Bessel polynomials. The symmetric components of the
Cayley transforms have strictly interlacing zeros on the open upper
unit semicircle. We locate the transition at which a reciprocal
pair joins the circle and determine its local asymptotics.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 33C45. Secondary 26C10, 30C15.}

\section{Introduction}

For \(n\ge2\) consider the Jacobi polynomials
\begin{equation}\label{eq:family}
 J_{n,a,\lambda}(z)=P_n^{(n+a+\lambda,-n-a)}(z),
 \qquad a>0,\quad \lambda>-2 .
\end{equation}
The second Jacobi index is below \(-n\), outside the range of
orthogonality for the classical positive weight on \((-1,1)\).
Each polynomial in \eqref{eq:family} is Hurwitz stable, meaning that
all its zeros lie in the open left half-plane. How far can the two
parameters vary independently while every convex combination of
polynomials of the same degree remains stable?

Write \(\mathcal R=[a,a+u]\times[\lambda,\lambda+v]\), with
\(u,v\ge0\). A \emph{mixture} on \(\mathcal R\) is a polynomial
\[
 R=\sum_{j=1}^N \omega_j J_{n,a_j,\lambda_j},\qquad
 (a_j,\lambda_j)\in\mathcal R,\quad
 \omega_j\ge0,\quad \sum_{j=1}^N\omega_j=1 .
\]
We allow line segments and single points as rectangles.

\begin{theorem}[Uniform bounds]\label{th:rectangle}
Fix \(u,v\ge0\). Every mixture on every rectangle of these side
lengths is Hurwitz stable for every \(n\ge2\) if and only if
\[
                         u\le2\quad\text{and}\quad v\le4 .
\]
If \(u>2\), for each fixed \(a,\lambda\) and all sufficiently large
\(n\), a mixture of the two endpoints of the lower horizontal edge
has a zero in the open right half-plane. If \(v>4\), for each fixed
\(\lambda\) and all sufficiently large \(n\), the same conclusion
holds for the endpoints of the left vertical edge for all
sufficiently large \(a\), which may depend on \(n\).
\end{theorem}

The degree and the position of the rectangle matter. For instance,
at \(n=3\) and \(\lambda=0\) every mixture on \(1\le a\le b\)
is stable precisely for \(1\le b<17+3\sqrt{39}\)
(Example~\ref{ex:cubic}). The following criterion applies to any
fixed rectangle. Define its two distinguished corners by
\[
 P_-=J_{n,a+u,\lambda},\qquad P_+=J_{n,a,\lambda+v},
 \qquad
 K_{\mathcal R}(y^2)=
 \frac{\im\big(P_+(\ii y)\overline{P_-(\ii y)}\big)}{y}
 \quad(y>0).
\]

\begin{theorem}[Two-corner criterion]\label{th:fixed}
Fix \(n\ge2\) and \(\mathcal R\) with \(u+v>0\).
Then \(K_{\mathcal R}\) is a real polynomial of degree \(n-1\).
The following conditions are equivalent.
\begin{enumerate}
\item Every mixture on \(\mathcal R\) is Hurwitz stable.
\item Every mixture of \(P_-\) and \(P_+\) is Hurwitz stable.
\item \(K_{\mathcal R}(x)>0\) for every \(x>0\).
\end{enumerate}
If \(K_{\mathcal R}\) is negative somewhere on \((0,\infty)\), a
mixture of the two corners has a zero in the open right half-plane.
If \(K_{\mathcal R}\) is nonnegative there but vanishes, all mixtures
have their zeros in the closed left half-plane. In this case any
mixture with an imaginary-axis zero is supported on the two corners.
\end{theorem}

In the setting of polynomial polytopes, the edge theorem of
Bartlett, Hollot and Lin \cite{BHL} reduces a stability test to
exposed edges. Here the parameter set is continuous. Theorem~\ref{th:fixed}
selects a single segment in coefficient space by showing that
\(\arg J_{n,a,\lambda}(\ii y)\), continued from \(y=0\), decreases
with \(a\) and increases with \(\lambda\) for every \(y>0\).
The second comparison requires a quantitative estimate for the
derivative polynomial when \(\lambda\) is near \(-2\).

The constants in Theorem~\ref{th:rectangle} enter twice. At widths
\(2,4\) the two Jacobi indices each increase by two from \(P_-\) to
\(P_+\). Two successive unit shifts give an expansion of
\(K_{\mathcal R}(x)\) in powers of \(1+x\) with positive coefficients.
For the converse, two limiting ratios have arguments approaching
\(u\pi/2\) and \(-v\pi/4\), respectively. Once either magnitude
exceeds \(\pi\), cancellation occurs inside the right half-plane.
The vertical limit also gives a sharp width of four for the
generalized Bessel family (Corollary~\ref{cor:bessel}).

\subsection{The interlacing question}

For a real polynomial \(P\) of degree \(n\), write the symmetric
decomposition \cite{BS} of its Cayley transform as
\begin{equation}\label{eq:cayley}
 F_P(x)=(1+x)^nP\left(\frac{x-1}{x+1}\right)=S_P(x)+xT_P(x),
\end{equation}
where \(S_P(x)=x^n S_P(1/x)\) and
\(T_P(x)=x^{n-1}T_P(1/x)\). Explicitly,
\(T_P=(F_P-x^n F_P(1/x))/(x-1)\).
For \(P=J_{n,a,\lambda}\), Zhang, Huang and Ma
\cite[Theorem 3 and Remark 1]{ZHM} proved interlacing on the open
upper unit semicircle for \(n\ge4\), \(\lambda=0\), \(0<a\le1\),
and asked whether the parameter region could be enlarged.
Their parameter \(r\) equals \(a-1/2\).

\begin{corollary}\label{cor:circle}
For each \(P=J_{n,a,\lambda}\) in \eqref{eq:family}, the zeros of
\(S_P\) and \(T_P\) on the open upper unit semicircle are simple
and strictly alternate. The same holds for every mixture on a
rectangle satisfying the criterion of Theorem~\ref{th:fixed},
in particular whenever \(u\le2\) and \(v\le4\).
\end{corollary}

For a single polynomial, Lemmas~\ref{lem:energy} and~\ref{lem:HB}
and the substitution \eqref{eq:lift} suffice to prove this corollary.
The stronger phase inequalities in \cite[Lemma 1]{ZHM} have a
smaller range, determined in Section~\ref{sec:phase}. Even where
interlacing persists, the counts may change. A rank-one perturbation of a Krawtchouk matrix determines when
a positive reciprocal pair of \(S_P\) meets at \(1\) and moves
onto the circle (Theorem~\ref{th:threshold}).

\subsection{Related results}

Interlacing under changes of classical Jacobi parameters was
studied by Driver, Jordaan and Mbuyi \cite{DJM,DJM09}. For example,
\cite[Corollary 2.3]{DJM09} treats linear combinations of degrees
\(n\) and \(n-1\) with both indices greater than \(-1\).
Here the mixtures have fixed degree, and interlacing concerns the
symmetric components in \eqref{eq:cayley}. In a real variable,
each root index has its own interval throughout a stable rectangle
(Theorem~\ref{th:intervals}). This gives a common interlacing in the
sense of \cite[Sec.~4]{MSS}. We also compare consecutive degrees.

The Laguerre derivative sum studied by Charalambides and Csord\'as
\cite{CC} can be written as
\[
 \sum_{k=0}^n(-1)^k z^k \frac{\dd^k}{\dd x^k}
   L_n^{(\alpha)}(x)\bigg|_{x=0}
 =\sum_{k=0}^n\binom{n+\alpha}{n-k}z^k
 = P_n^{(\alpha,-n-\alpha)}(1+2z).
\]
Here the Jacobi indices sum to \(-n\), whereas those in
\eqref{eq:family} sum to \(\lambda>-2\).
The member \(a=1/2,\lambda=0\) of our family is the Boros--Moll
polynomial. Its zeros satisfy the disk bound
\(\lvert1+z\rvert<1\) \cite{BM,LSM}. Section~\ref{sec:elementary}
gives a short extension of this bound.


\section{A positive expansion and a half-plane bound}\label{sec:energy}

From now on write \(P=J_{n,a,\lambda}\) and use
\[
 d=\lambda+2,\quad b=n-1+d,\quad A=2n+\lambda+2a,\quad
 L_j=(n-j)(b+j),\quad L=L_0=nb.
\]
The Jacobi expansion at \(-1\) and the differential equation
\cite[Secs.~18.5, 18.8 and 18.9]{DLMF} read
\begin{align}
 P(z)&=\sum_{k=0}^n p_k(1+z)^k,\qquad
 p_k=\frac{(a)_{n-k}(b)_k}{(n-k)!\,k!\,2^k}>0,\label{eq:exp}\\
 (1-z^2)P''&=(A+dz)P'-LP .\label{eq:ode}
\end{align}
Here \((u)_j\) denotes the rising factorial. The expansion follows,
for instance, by evaluating \(P^{(k)}\) at \(-1\) and using
\(\binom{-a}{n-k}=(-1)^{n-k}(a)_{n-k}/(n-k)!\).
In particular \(P(-1)>0\). We use \(a=0\) only as a limit,
where \(P(z)=p_n(1+z)^n\). All strict coefficient inequalities
below assume \(a>0\).

\begin{lemma}\label{lem:energy}
Let \(a>0\). Write \(f_j=P^{(j)}\) and define \(U_j(1-z^2)=f_j(z)f_j(-z)\).
For \(0\le j<n\),
\begin{equation}\label{eq:energy}
 L_j U_j'(t)=t U_{j+1}'(t)+(d+2j)U_{j+1}(t).
\end{equation}
Every coefficient of \(U_j\) up to degree \(n-j\) is positive.
In particular \(P\) is Hurwitz stable.
\end{lemma}
\begin{proof}
Differentiating \eqref{eq:ode} gives
\begin{equation}\label{eq:chain}
 (1-z^2)f_{j+2}=(A+(d+2j)z)f_{j+1}-L_j f_j .
\end{equation}
Multiply by \(f_{j+1}(-z)\) and subtract the reflected equation
multiplied by \(f_{j+1}(z)\). The two terms involving \(A\) cancel.
Writing \(t=1-z^2\), we obtain
\[
 t\,\frac{\dd}{\dd z}U_{j+1}(t)
 = 2(d+2j)z U_{j+1}(t)+L_j\frac{\dd}{\dd z}U_j(t).
\]
Cancel the polynomial factor \(-2z\). The constant term
\(f_j(1)f_j(-1)\) is positive by \eqref{eq:exp}. For \(k\ge1\),
\[
 [t^k]U_j=\frac{k-1+d+2j}{kL_j}[t^{k-1}]U_{j+1}.
\]
Descending from \(U_n\) proves the assertion. Consequently
\(\lvert P(\ii y)\rvert^2=U_0(1+y^2)>0\) for real \(y\). As \(a\)
decreases to zero the leading coefficient \(p_n\) stays fixed and no
root crosses the imaginary axis, including at the endpoint. All roots
at \(a=0\) equal \(-1\), which proves stability.
\end{proof}

For a real polynomial \(R\) write \(U_R(t)=R(z)R(-z)\) and
\begin{equation}\label{eq:W}
 R'(z)R(-z)=W_R(t)-zU_R'(t),\qquad t=1-z^2.
\end{equation}
The odd part follows by differentiation. We use \(U=U_P=U_0\)
and \(W=W_P\).

\begin{lemma}\label{lem:speed}
With \(c_k=[t^k]U\) one has
\begin{align}
 [t^{k-1}]W&=\frac{Ak}{2k+d-2}c_k\qquad(1\le k\le n),\label{eq:weights}\\
 \frac{c_{k+1}}{c_k}
 &=\frac{(d+2k)(d+2k-1)}{d+k-1}
   \frac{(b+k)(n-k)}{4(k+1)(b+a+k)(a+n-k-1)}
       \qquad(0\le k<n).\label{eq:ratio}
\end{align}
For \(k=0\) the first factor in \eqref{eq:ratio} means \(d\).
The continuous phase \(\Phi(\theta)=\arg P(\ii\tan\theta)\) starting
at zero satisfies
\begin{equation}\label{eq:angle}
 \Phi'(\theta)=\frac{tW(t)}{U(t)}>0,\qquad t=\sec^2\theta,\qquad
 \Phi(\pi/2-)=n\pi/2 .
\end{equation}
\end{lemma}
\begin{proof}
Differentiate \eqref{eq:W} with \(R=P\), multiply by \(t\) and take
the odd part using \eqref{eq:ode}. This gives
\(2tW'+dW=A U'\), proving \eqref{eq:weights}.
Iterating \eqref{eq:energy} yields
\[
 c_k=\frac{(d+k-1)_k}{k!\prod_{j=0}^{k-1} L_j}
           f_k(1)f_k(-1).
\]
The endpoint factors are
\(2^{-k}(b)_k\binom{2n+\lambda+a}{n-k}\) and
\(2^{-k}(b)_k(a)_{n-k}/(n-k)!\), respectively.
Taking ratios gives \eqref{eq:ratio}. Formula \eqref{eq:W} at
\(z=\ii\tan\theta\) gives the derivative. For the limit, each root
\(\rho\) of \(P\), counted with multiplicity, contributes
\[
 \frac{-\re\rho}{(\re\rho)^2+(y-\im\rho)^2}
\]
to \(\dd\arg P(\ii y)/\dd y\). The sum is even by conjugation. The integral of a term over
the real line is \(\pi\) for \(\re\rho<0\), and \(-\pi\) for
\(\re\rho>0\). More generally, for a real polynomial of degree
\(n\) positive at zero and with no imaginary-axis zeros, the total
phase change on \(0\le y<\infty\) is
\[
                   (n-2N_+)\pi/2 ,
\]
where \(N_+\) counts open right half-plane zeros with multiplicity.
In our case \(N_+=0\) by Lemma~\ref{lem:energy}.
\end{proof}

\subsection{An elementary region}\label{sec:elementary}
For \(\lambda\ge0\) and \(a\le 1+\lambda/(2n)\),
\eqref{eq:exp} gives \(p_0<p_1\le\cdots\le p_n\). Indeed, for
\(\ell=n-k\),
\[
 p_k\le p_{k+1}\quad\Longleftrightarrow\quad
 a\le1+\frac{\ell(\ell-1+\lambda)}{2(n-\ell+1)} .
\]
The Enestr\"om--Kakeya argument is short. At a zero \(z=w-1\),
multiplication by \(1-w\) gives
\(p_n w^{n+1}=p_0+\sum_{k=1}^n(p_k-p_{k-1})w^k\).
The triangle inequality excludes \(|w|>1\). Equality on the unit
circle would force \(w=1\) since \(p_1>p_0>0\), contradicting
\(P(0)>0\). This proves \(|1+z|<1\). Above that range
\(p_{n-1}>p_n\) and this argument stops.


\section{Motion in both parameters}\label{sec:motion}

The key signs, for every \(0<\theta<\pi/2\), are
\begin{equation}\label{eq:signs}
   \partial_a\Phi(\theta)<0<\partial_\lambda\Phi(\theta).
\end{equation}
Here and below we hold \(n\) and the other parameter fixed. First we
record two elementary comparisons.

\begin{lemma}\label{lem:harmonic}
Let \(G\) be rational with real coefficients and no poles in the closed
right half-plane, with a finite limit at infinity. If
\(\dd\re G(\ii y)/\dd y>0\) for \(y>0\), then
\(\im G(\ii y)>0\) for \(y>0\).
\end{lemma}
\begin{proof}
The imaginary part is zero on the positive real axis and tends to
zero at infinity. A negative minimum on the closed first quadrant
would be attained at a finite point. The minimum principle forces
this point onto the positive imaginary axis. But the inward derivative
there is \(\partial_x\im G(\ii y)=-\partial_y\re G(\ii y)<0\).
This also excludes a zero there once nonnegativity is known.
\end{proof}

For weights proportional to \(u_k t^k\) with \(u_k>0\), the derivative
of the mean of numbers \(v_k\) with respect to \(\log t\) is
\(\Cov(k,v_k)\). This is positive if \(v_k\) increases strictly,
since, for normalized weights \(w_k\),
\[
 2\Cov(k,v_k)=\sum_{j,k} w_jw_k(k-j)(v_k-v_j).
\]
For any parameter \(\xi\), differentiation at fixed \(t\) gives
\begin{equation}\label{eq:cov}
 \partial_\xi(\E v_k)=\E(\partial_\xi v_k)+\Cov(v_k,\partial_\xi\log u_k).
\end{equation}
In \eqref{eq:ratio}, \(c_{k+1}/c_k\) decreases strictly with \(a\).
Thus \(-\partial_a\log c_k\) increases strictly with \(k\).
Put \(G=-(\partial_a P)/P\). Since \(p_n\) is independent of \(a\),
\(G\) vanishes at infinity. At \(t=1+y^2\) we have
\[
 2\re G(\ii y)=-\partial_a\log U(t)=
 \frac{\sum_k c_k t^k(-\partial_a\log c_k)}{\sum_k c_k t^k}.
\]
Its \(y\)-derivative is positive. Lemmas~\ref{lem:energy}
and~\ref{lem:harmonic} give
\(-\partial_a\Phi(\arctan y)=\im G(\ii y)>0\).

For the second sign direct comparison can fail.
Indeed, \(\partial_d\log(c_2/c_1)\) tends to \(-\infty\) as
\(d\downarrow0\). We make the comparison one derivative higher and
obtain a quantitative lower bound before returning to \(P\).

\subsection{A bound for the derivative polynomial}

Put \(m=n-1\) and \(Q=P'\), so
\[
 Q=\tfrac b2 J_{m,a,\lambda+2},\qquad
 A=2m+d+2a,\qquad b=m+d .
\]
For \(y>0\), put \(t=1+y^2\). In the rest of this section let
\[
 \gamma_k=[t^k]U_Q,\qquad
 w_k=\frac{\gamma_k t^k}{U_Q(t)}\quad(0\le k\le m),\qquad
 \mu=\E k,\qquad h=\E h_k,\quad h_k=\frac{Ak}{2k+d},
\]
where expectations refer to the \(w_k\), and a dot denotes
\(\partial_\lambda=\partial_d\). In particular,
\begin{equation}\label{eq:qlog}
 t\,\frac{Q'(\ii y)}{Q(\ii y)}=h-\ii y\mu
\end{equation}
by \eqref{eq:W} and \eqref{eq:weights} applied to \(Q\).

\begin{lemma}\label{lem:lower}
We have \(\dot\mu\ge0\), \(\dot h\ge-\E F_k\), and
\begin{equation}\label{eq:lower}
 \frac1y\im\frac{\dot Q(\ii y)}{Q(\ii y)}
 >\frac{m-\mu}{2A},\qquad
 F_k=\frac{2k(m+a-k)}{(2k+d)^2}.
\end{equation}
\end{lemma}
\begin{proof}
Set \(D_k=\partial_d\log\gamma_k\). From \eqref{eq:ratio} with
\(d,b,n\) replaced by \(d+2,b+1,m\) we find
\begin{align*}
 &\left(D_{k+1}-\frac{k+1}{2k+d+2}\right)
   -\left(D_k-\frac{k}{2k+d}\right)\\
 &\qquad=
 \frac{2k}{(2k+d)(2k+d+2)}
 -\frac{k}{(2k+d+1)(k+d+1)}
 +\frac{a}{(b+k+1)(b+a+k+1)}>0 .
\end{align*}
For \(k>0\) the first term dominates the second in magnitude since
\(2(k+d+1)>2k+d+2\). At \(k=0\) the last term suffices.
In particular \(D_k\) increases.
Equation \eqref{eq:cov}, monotonicity of \(h_k\) in \(k\) and
\(\dot h_k=-F_k\) give both derivative bounds.

Apply Lemma~\ref{lem:harmonic} to
\[
 G(z)=\frac{\dot Q(z)}{Q(z)}
       -\frac{1}{2A}\left((1-z^2)\frac{Q'(z)}{Q(z)}+m z\right).
\]
Indeed, \(Q'/Q=m/z+O(z^{-2})\) at infinity, so the expression
in parentheses is bounded, as is \(\dot Q/Q\). The proof of
Lemma~\ref{lem:energy} applies to \(Q\) even when \(m=1\), since
its shifted parameter is \(d+2>0\).
By \eqref{eq:qlog}, \(2\re G(\ii y)=\E[D_k-k/(2k+d)]\).
Its derivative in \(y\) is positive by the preceding comparison.
The imaginary part now gives \eqref{eq:lower}.
\end{proof}

\subsection{Returning to the original degree}

\begin{proposition}\label{prop:motion}
Both strict inequalities in \eqref{eq:signs} hold for all
\(a>0\), \(\lambda>-2\), \(n\ge2\).
\end{proposition}
\begin{proof}
It remains to prove the second one. By \eqref{eq:ode} and
\eqref{eq:qlog},
\[
 L\frac{P(\ii y)}{Q(\ii y)}=X+\ii yY,\qquad
 X=A-h>A/2,\quad Y=d+\mu,\quad D=X^2+y^2Y^2 .
\]
The bound on \(X\) follows from \(h_k<A/2\). Logarithmic
differentiation in \(d\) contributes no imaginary part from \(L\).
Using Lemma~\ref{lem:lower} gives
\begin{align}
 \frac D y\,\partial_\lambda\Phi(\arctan y)
 &=\frac D y\,\im\frac{\dot Q(\ii y)}{Q(\ii y)}
    +X\dot Y-Y\dot X \notag\\
 &>\frac{D(m-\mu)}{2A}+ X-Y-Y\,\E F_k .\label{eq:transfer}
\end{align}
Indeed \(\dot Y\ge1\) and \(\dot X\le1+\E F_k\).
Put \(v_k=2(m+a-k)/(2k+d)\). Since \(A=2(m+a)+d\),
\[
 A-h_k-(d+k)=(d+k)v_k,\qquad F_k=\frac{k}{2k+d}v_k .
\]
Averaging the first identity gives \(X-Y=\E[(d+k)v_k]\).
As \(Y=d+\mu\) and \(0\le F_k\le v_k\),
\[
 Y\,\E F_k-(X-Y)\le \E[(\mu-k)F_k]\le \E[(\mu-k)_+F_k].
\]
It suffices to show
\begin{equation}\label{eq:need}
 \E[(\mu-k)_+ F_k]\le \frac{D(m-\mu)}{2A}.
\end{equation}

Only \(k=1\) needs care. Put
\[
 s=\frac{\mu}{m},\qquad R=\frac{A^2}{4m^2}>1,\qquad
 u=\frac{t-1}{R},\qquad \eta=\frac4{(d+2)^2}.
\]
Since \(X>A/2\) and \(Y\ge\mu\),
\[
 \frac{D}{2A}\ge\frac{A}{8}+\frac{(t-1)\mu^2}{2A}
    =\frac{A}{8}(1+us^2).
\]
For \(k\ge2\), \(F_k\le A/(4k)\le A/8\) and
\((\mu-k)_+\le m-k\). Also \(F_0=0\).
For \(k=1\), \(F_1\le A\eta/4\) and
\((\mu-1)_+\le s(m-1)\). Consequently
\[
 \frac8A\E[(\mu-k)_+F_k]
 \le 2\eta s w_1(m-1)+\sum_{k=2}^m w_k(m-k).
\]
Compare this with \((1+us^2)\sum_{k=0}^m w_k(m-k)\).
Retaining the factor \(1+us^2\) just for \(k=1\), we need only
\begin{equation}\label{eq:pair}
 w_1(m-1)\big[2\eta s-1-us^2\big]\le w_0 m .
\end{equation}
This is immediate for \(m=1\) or \(d\ge1\), since in the latter
case \(2\eta<1\). Otherwise, using \(0<\eta\le1\),
\[
 2\eta s-1-us^2\le\eta(2s-1-us^2)
 \le\eta(1-u)_+\le\eta R/t .
\]
Here \(2s-1\le s^2\) and \(0\le s\le1\). For \(u<1\)
the final step follows from
\(t(R+1-t)\le (R+1)^2/4\le R^2\).
By \eqref{eq:ratio} for \(Q\),
\[
 \frac{w_1}{w_0}=
 \frac{(d+2)m(b+1)t}{4(b+1+a)(m-1+a)} .
\]
Consequently
\[
 \frac{w_1}{w_0}\frac{m-1}{m}\frac{\eta R}{t}
 =\frac{(m-1)(b+1)}{(d+2)m^2}
   \frac{(m+a+d/2)^2}{(b+1+a)(m-1+a)}
 \le\frac{(1+d/(2m))^2}{d+2}<1 .
\]
The fraction depending on \(a\) decreases, since its denominator
is its numerator minus \((1+d/2)^2\). We used \(m\ge2\) and
\(0<d<1\) in the last step. This proves \eqref{eq:pair} and
\eqref{eq:need}, hence strict positivity in \eqref{eq:transfer}.
\end{proof}

\section{Optimal rectangles}\label{sec:rectangle}

For real polynomials \(P,Q\) define the alternating bilinear form
\begin{equation}\label{eq:K}
 [P,Q](t)=\frac{Q(z)P(-z)-Q(-z)P(z)}{2z},\qquad t=1-z^2 .
\end{equation}
The quotient is an even polynomial in \(z\). At \(z=\ii y\), \(y>0\),
its value is \(\im(Q(\ii y)\overline{P(\ii y)})/y\).

\subsection{Why two corners suffice}

\begin{proof}[Proof of Theorem~\ref{th:fixed}]
We have \(K_{\mathcal R}(x)=[P_-,P_+](1+x)\). To see its degree,
write \(J=p_n(z^n+\ell z^{n-1}+\cdots)\). By \eqref{eq:exp},
\[
 \ell=n+\frac{p_{n-1}}{p_n}=n+\frac{2na}{2n+\lambda}.
\]
Thus \([x^{n-1}]K_{\mathcal R}=p_n^-p_n^+(\ell_- -\ell_+)>0\),
with superscripts and subscripts denoting the two corners. Higher
powers are absent by \eqref{eq:K}.

Write \(\phi_\pm(y)\) for the continuous arguments of
\(P_\pm(\ii y)\) starting at zero and set
\(\Delta(y)=\phi_+(y)-\phi_-(y)\). Proposition~\ref{prop:motion}
places every argument between these two, with either extreme attained
only at the corresponding corner. For \(y>0\),
\[
 \Delta(y)>0,\qquad
 y K_{\mathcal R}(y^2)
  =\lvert P_-(\ii y)P_+(\ii y)\rvert\sin\Delta(y).
\]
If \(K_{\mathcal R}>0\) on the positive axis, continuity from
\(\Delta(0)=0\) forces \(\Delta(y)<\pi\) for every \(y>0\).
After rotation by \(-(\phi_-+\phi_+)/2\), every value has strictly
positive real part. No mixture vanishes on the imaginary axis,
by positivity at zero and conjugation. The segment from a single
member to any mixture consists of mixtures with positive leading
coefficient. Its number of zeros in the right half-plane is constant,
hence zero by Lemma~\ref{lem:energy}. This proves (iii) implies (i).
Clearly (i) implies (ii). If (iii) fails, \(\Delta\) must first
reach \(\pi\) at some \(y>0\). At that point the two corner values
are opposite in direction, so a positive combination vanishes.
This proves (ii) implies (iii).

If \(K_{\mathcal R}(y_0^2)<0\), then \(\Delta(y_0)>\pi\).
By Lemma~\ref{lem:energy}, both corners admit continuous arguments
on the closed right half-plane, equal to zero on the positive real
axis. For small \(\epsilon>0\) their difference at
\(\epsilon+\ii y_0\) is still greater than \(\pi\). On the vertical
segment from \(\epsilon\) to that point the difference attains
\(\pi\), giving cancellation in the open right half-plane.

Finally, \(K_{\mathcal R}\ge0\) implies \(\Delta\le\pi\), since
a continuous path past \(\pi\) would have negative sine somewhere.
Contract \(\mathcal R\) about its centre by a factor \(0<r<1\).
The new phase difference is strictly smaller at every \(y>0\),
even if one side has length zero. Move each summand by the same
contraction. The resulting mixture is stable. Letting \(r\uparrow1\)
excludes open right half-plane zeros by continuity. At a frequency
where \(\Delta=\pi\), rotation by the negative midpoint angle gives
nonnegative real parts, strictly positive away from the two corners.
Thus each positive root \(y^2\) of \(K_{\mathcal R}\) gives
precisely one vanishing mixture at \(\ii y\). Up to normalization
it is \(P_-+cP_+\), where
\(c=\lvert P_-(\ii y)\rvert/\lvert P_+(\ii y)\rvert\).
\end{proof}

For algebraic parameters the criterion is an exact univariate test.
The positive leading coefficient makes strict positivity on
\((0,\infty)\) equivalent to the absence of a positive real root.
An odd-multiplicity positive root gives a sign change and hence
an unstable mixture. If positive roots exist and all have even
multiplicity, contact with the imaginary axis occurs without any
zeros entering the open right half-plane.

\subsection{A positive expansion at opposite corners}

The two opposite corners of interest have a special feature. Moving
from one to the other increases both Jacobi indices by two.
The intermediate shift by one will be useful.

\begin{lemma}\label{lem:corner}
Put
\[
 P_-=J_{n,a+2,\lambda},\qquad
 C=J_{n,a+1,\lambda+2},\qquad P_+=J_{n,a,\lambda+4}.
\]
Every coefficient of \([P_-,P_+]\) in degrees \(0,\ldots,n-1\)
is strictly positive.
\end{lemma}
\begin{proof}
Use the local notation
\[
 H=2n+d,\qquad D=H+2a+2,\qquad B=n+d+1.
\]
The constant multiplying the first derivative in \eqref{eq:ode}
at \(z=0\) is \(D\) for all three polynomials. We need the two
contiguous relations
\begin{align*}
 (B-2)(B-1)C&=(B-2)H P_-+(Hz-D)P_-',\\
 B(B+1)P_+&=B(H+2)C+((H+2)z-D)C'.
\end{align*}
To check the first, write \(p_k^-,p_k^C\) for the coefficients
of \((1+z)^k\) and put \(p^-_{n+1}=0\). The coefficient on the
right, divided by \(p_k^-\), is
\begin{align*}
 H(B-2+k)-(H+D)(k+1)\frac{p^-_{k+1}}{p^-_k}
 &=\frac{(a+1)(B-2+k)(B-1+k)}{a+1+n-k}\\
 &=(B-2)(B-1)\frac{p^C_k}{p^-_k}
\end{align*}
by \eqref{eq:exp}. The second calculation replaces \(a,d\) by
\(a-1,d+2\), leaving \(D\) unchanged. Both denominators are
positive, including at \(k=n\).

Differentiate the first relation and use \eqref{eq:ode} to get
\begin{align*}
 (B-2)(B-1)tC'={}&(B-1)HtP_-'\\
 &+(Hz-D)\big((D+dz)P_-'-n(B-2)P_-\big).
\end{align*}
Eliminating \(P_-'\) between this and the original relation yields
\[
 (D^2-H^2)P_-=(D^2-dH-nHt-2nDz)C+(Hz-D)tC'.
\]
Thus both endpoints are expressed in terms of \(C,C'\).

Write \(U=U_C\), \(W=W_C\) locally and set
\[
 g=(d+2)D^2-dH(H+2),\quad f=D(D^2-H^2-4n),
 \quad N=(D^2-H^2)B(B+1).
\]
All three constants are positive since \(D>H+2\). Expanding
\eqref{eq:K} with the preceding identities and using
\(C'(z)C(-z)=W-zU'\) gives
\begin{align}
 N[P_-,P_+]
 &=2DnB(H+2)U-2Dt U_{C'}+gW+fU'\notag\\
 &\quad-H(H+1)(H+2)tW-D(dH+3d+2)tU'.\label{eq:corner}
\end{align}
To check the sign, put \(u_k=[t^k]U\). From \eqref{eq:energy}
and \eqref{eq:weights},
\[
 [t^k](t U_{C'})=\frac{knB}{d+k+1}u_k,\qquad
 [t^k](tW)=\frac{Dk}{d+2k}u_k .
\]
Apart from \(gW+fU'\), the coefficient of \(t^k\) on the right
of \eqref{eq:corner}, divided by \(D u_k\), is
\begin{align*}
 &2nB(H+2)-\frac{2knB}{d+k+1}
 -\frac{kH(H+1)(H+2)}{d+2k}-k(dH+3d+2)\\
 &\qquad=\frac{2(n-k)(B+k)}{(d+2k)(d+k+1)}
 \big[d(H+2)(d+k+1)+(d+2)k\big].
\end{align*}
This expression is positive for \(0\le k<n\) and vanishes at
\(k=n\). The coefficients of \(gW+fU'\) are strictly positive
through degree \(n-1\) by Lemmas~\ref{lem:energy} and~\ref{lem:speed}.
Since \(N>0\), this proves the claim.
\end{proof}

\begin{proof}[Proof of sufficiency in Theorem~\ref{th:rectangle}]
Enlarge the rectangle to one with side lengths \(2,4\) and the
same lower left corner. Lemma~\ref{lem:corner} gives
\(K_{\mathcal R}(x)>0\) for every \(x>0\) on the enlarged
rectangle. Theorem~\ref{th:fixed} applies there, and every mixture
on the original rectangle is among the mixtures just considered.
\end{proof}

\subsection{Two limits in the right half-plane}

We prove necessity using locally uniform limits in
\(\mathbb H=\{z:\re z>0\}\). All powers below use the branch that
is positive on the positive real axis. We record the reflected
limits as well for use in Section~\ref{sec:roots}.

\begin{lemma}\label{lem:large}
Fix \(a>0,\lambda>-2\). Locally uniformly in \(\mathbb H\), as
\(n\to\infty\),
\begin{equation}\label{eq:large}
 \frac{J_{n,a,\lambda}(z)}{p_n(1+z)^n}
 \longrightarrow \left(\frac{z}{1+z}\right)^{-a},
 \qquad \frac{J_{n,a,\lambda}(-z)}{J_{n,a,\lambda}(z)}
 \longrightarrow 0.
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:exp} the first quotient is
\[
 \sum_{\ell=0}^n\frac{(a)_\ell}{\ell!}(1+z)^{-\ell}
      \prod_{j=0}^{\ell-1}\frac{2(n-j)}{2n+\lambda-j}.
\]
Only the factors with \(j=0,1\) can exceed one, and each is at
most two. Thus the product is bounded by four and tends to one
for fixed \(\ell\). On each compact subset of \(\mathbb H\) we
have \(\lvert1+z\rvert^{-1}\le r<1\), so the binomial series
gives the first limit by dominated convergence.
Replacing \(z\) by \(-z\) in the numerator only introduces the
additional factor \(((1-z)/(1+z))^{n-\ell}\) in each summand.
Its modulus is at most one and tends to zero locally uniformly
for fixed \(\ell\). This proves the second limit.
\end{proof}

For the other direction we need the generalized Bessel polynomials
of \cite[18.34.1 and 18.34.8]{DLMF}, in the scaling
\begin{equation}\label{eq:bessel}
 B_{n,d}(z)=\sum_{k=0}^n\binom nk(b)_k\left(\frac{z}{2n}\right)^k
 =\lim_{a\to\infty}\frac{n!}{a^n}J_{n,a,\lambda}(az/n),
 \qquad b=n+d-1 .
\end{equation}
The limit for fixed \(n\) follows coefficientwise from
\eqref{eq:exp}. In standard notation \(B_{n,d}(z)=y_n(z/n;d)\).
Stability of individual members is classical, even for
\(d\ge-1\) when \(n\ge2\) \cite[Theorem 4.3]{BSV}.
For large-degree expansions see L\'opez and
Temme \cite{LT}. We derive the two ratios we need directly from the positive
coefficients.

\begin{lemma}\label{lem:bessel}
For fixed \(d,v>0\), locally uniformly in \(\mathbb H\), as
\(n\to\infty\),
\begin{equation}\label{eq:bratio}
 \frac{B_{n,d}(z)}{B_{n,d+v}(z)}
 \longrightarrow (1+q(z))^{-v},\qquad
 \frac{B_{n,d}(-z)}{B_{n,d}(z)}\longrightarrow 0,\qquad
 q(z)=\frac{z}{1+\sqrt{1+z^2}} .
\end{equation}
The square root is the principal one.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:energy}, \eqref{eq:bessel} and Hurwitz's theorem,
\(B_{n,d}\) has no zeros in \(\mathbb H\). Moreover
\(|B_{n,d}(\ii y)|^2\) has nonnegative coefficients as a polynomial
in \(y^2\), by taking the same limit of the scaled reflected
products in Lemma~\ref{lem:energy}. Its constant term is one.
Consequently for \(0\le s\le1\)
\[
 \left|\frac{B_{n,d}(sz)}{B_{n,d}(z)}\right|\le1
 \quad(z\in\mathbb H).
\]
Indeed the inequality holds on the imaginary axis and at infinity,
so the maximum principle applies on expanding half-disks.
The same argument bounds the
reflected ratio in \eqref{eq:bratio} by one. If \(S\) has beta
distribution with parameters \(b,v\), then
\(\E S^k=(b)_k/(b+v)_k\). Thus
\(B_{n,d}(z)=\E B_{n,d+v}(Sz)\), proving the same bound for the
first ratio.

It suffices by Vitali's theorem to compute both limits at each
\(x>0\). Normalize the summands of \(B_{n,d}(x)\) to probabilities
\(\pi_{n,k}\). Their consecutive ratios
\[
 \frac{\pi_{n,k+1}}{\pi_{n,k}}
 =\frac{x(n-k)(b+k)}{2n(k+1)}
\]
decrease in \(k\), since \(b>1\). For \(k/n\to r\in(0,1)\) the
ratio tends to \(x(1-r^2)/(2r)\), equal to one at \(r=q(x)\).
Put \(r=q(x)\) and fix \(0<\epsilon<\min(r,1-r)\).
For all large \(n\), on \(k/n\ge r+\epsilon/2\) the forward ratios
are at most some \(\rho_+<1\). On \(k/n\le r-\epsilon/2\) the
backward ratios are at most some \(\rho_-<1\). It follows by
summing from either end of the smaller neighborhood, with
\(\rho=\max(\rho_+,\rho_-)\), that
\[
 \sum_{\lvert k/n-r\rvert\ge\epsilon}\pi_{n,k}
 \ \le\ \frac{2\rho^{\lfloor n\epsilon/2\rfloor-1}}{1-\rho}
 \ \longrightarrow\ 0.
\]
The ratio comparison also puts any maximizing index \(k_n\)
at \(k_n/n\to r\). Thus for each fixed integer \(j\),
\(\pi_{n,k_n+j}/\pi_{n,k_n}\to1\). Summing for \(|j|\le M\)
gives \(\limsup_n\max_k\pi_{n,k}\le1/(2M+1)\). Letting \(M\)
increase proves that the maximum tends to zero. By splitting a
unimodal sequence at a maximum, the absolute value of its alternating
sum is at most twice this maximum. This proves the reflected limit.

For the first ratio take the probabilities with \(d\) replaced by
\(d+v\). The ratio at \(x\) is their mean of \((b)_k/(b+v)_k\).
Uniformly for \(0\le k\le n\),
\begin{align*}
 \log\frac{(b)_k}{(b+v)_k}
 &=-\sum_{j=0}^{k-1}\log\left(1+\frac{v}{b+j}\right)
   =-v\sum_{j=0}^{k-1}\frac1{n+j}+O(n^{-1})\\
 &=-v\log(1+k/n)+O(n^{-1}).
\end{align*}
Indeed \(b=n+O(1)\), so the error in each summand is \(O(n^{-2})\),
and integral comparison gives the last estimate. Concentration at
\(r\) proves the claimed limit at \(x\).

For \(z\in\mathbb H\), \(1+z^2\) avoids the nonpositive real axis.
The principal square root \(w=\sqrt{1+z^2}\) has positive real part,
and \(\im w\) has the same weak sign as \(\im z\). Hence
\[
 \re q(z)=\frac{\re z(1+\re w)+\im z\,\im w}{|1+w|^2}>0.
\]
This identifies the holomorphic limit given by Vitali's theorem.
\end{proof}

\begin{proof}[Proof of necessity in Theorem~\ref{th:rectangle}]
In the horizontal direction let \(P,Q\) be the polynomials at
\(a,a+u\) with the same \(\lambda\). In the vertical direction
use \(B_{n,d},B_{n,d+v}\) first. The respective limits of \(P/Q\)
in the two cases are
\[
 R_1(z)=\left(\frac{z}{1+z}\right)^u,\qquad
 R_2(z)=(1+q(z))^{-v}
\]
by Lemmas~\ref{lem:large} and~\ref{lem:bessel}. Here \(p_n\) is
independent of \(a\). Both functions have continuous arguments
starting at zero on the positive real axis. In the open first
quadrant the argument of \(z/(1+z)\) tends to \(\pi/2\) along
\(z=s^2+\ii s\) as \(s\downarrow0\). The argument of \(1+q(z)\)
tends to \(\pi/4\) as \(z\to\ii\) from the right, since then
\(q(z)\to\ii\). On an arc from the positive axis to a point
sufficiently close to the respective limit, the continuous argument
of the ratio therefore crosses \(\pi\) or \(-\pi\) whenever the
corresponding bound is exceeded.

Thus for \(u>2\) or \(v>4\), respectively, the corresponding
\(R_i\) takes a strictly negative value \(-c\) in the open first
quadrant. Choose a closed disk there around such a point with
\(R_i+c\) nonzero on its boundary. By Rouch\'e's theorem \(P/Q+c\) has a zero inside, with none on
the boundary, for all sufficiently large \(n\). The denominator
is zero-free there. This proves the horizontal assertion.

For the vertical assertion we have so far obtained a zero of
\(B_{n,d}+cB_{n,d+v}\). Fix any such large \(n\). By
\eqref{eq:bessel}, uniformly on the disk,
\[
 \frac{n!}{a^n}\left(J_{n,a,\lambda}(az/n)
     +cJ_{n,a,\lambda+v}(az/n)\right)
 \ \longrightarrow\ B_{n,d}(z)+cB_{n,d+v}(z)
 \qquad(a\to\infty).
\]
Rouch\'e's theorem applies a second time. The positive dilation
\(z\mapsto az/n\) preserves the right half-plane, and division by
\(1+c\) normalizes the weights. The lower bound on \(a\) is
allowed to depend on \(n\).
\end{proof}

\begin{corollary}\label{cor:bessel}
For each fixed \(d>0\) and \(v\ge0\), all convex combinations of
the polynomials \(B_{n,\delta}\), \(d\le\delta\le d+v\), are
Hurwitz stable for every \(n\ge2\) if and only if \(v\le4\).
For \(v>4\) a mixture of the endpoints is unstable for all
sufficiently large \(n\).
\end{corollary}
\begin{proof}
Necessity was proved above. For sufficiency, take \(v=4\).
Apply \eqref{eq:bessel} to the corner polynomials of
Lemma~\ref{lem:corner} using the same normalization and argument
\(az/n\) at both corners. The bounded shift from \(a\) to \(a+2\)
in \(P_-\) does not affect the limit. By positivity of the bracket
coefficients,
\[
 [P_-,P_+](1+(ay/n)^2)\ge [P_-,P_+](1).
\]
Multiplying by \((n!/a^n)^2a/n\) and taking limits gives, for \(y>0\),
\[
 \frac{\im(B_{n,d+4}(\ii y)\overline{B_{n,d}(\ii y)})}{y}
 \ge B_{n,d+4}'(0)-B_{n,d}'(0)=2 .
\]
In particular the limiting vectors \(V_j=B_{n,d+j}(\ii y)\)
for \(j=0,4\) span a sector of angle strictly less than \(\pi\).
For \(0\le j\le4\), the finite-\(a\) sector inequalities for
\(J_{n,a,\lambda+j}\) pass to the limit and give
\[
 \im(V_j\overline{V_0})\ge0,\qquad
 \im(V_4\overline{V_j})\ge0 .
\]
As \(V_j\ne0\) by the proof of Lemma~\ref{lem:bessel}, these two
inequalities place \(V_j\) in that same sector.
No combination can vanish there. Positivity at zero, conjugation
and the same line segment argument as before finish the proof.
\end{proof}

\subsection{A finite counterexample}

\begin{example}\label{ex:disk}
At horizontal width three a concrete example is
\(R=20J_{36,1/2,0}+J_{36,7/2,0}\). The convex combination \(R/21\)
has exactly one zero in \(\lvert1000z-2-511\ii\rvert<1\).
Indeed, write \(R((2+511\ii+u)/1000)=\sum_{j=0}^{36} b_j u^j\).
The required bounds are
\[
 \max\{|\re b_1|,|\im b_1|\}>75\cdot10^9,\qquad
 \sum_{j\ne1}(|\re b_j|+|\im b_j|)<56\cdot10^9 .
\]
For reproducibility, obtain \(h_k=[v^k]R(v-1)\) from
\eqref{eq:exp}. Starting with \(B=0\), replace
\(B\) by \((1002+511\ii+u)B/1000+h_k\) for \(k=36,35,\ldots,0\).
The coefficients of the resulting \(B\) give the bounds by rational
arithmetic. On \(|u|=1\) the linear term dominates all others
together. Rouch\'e's theorem gives the assertion, and the disk
lies in the open right half-plane.
\end{example}

\subsection{An exact boundary in degree three}

\begin{example}\label{ex:cubic}
Take \(n=3\) and \(\mathcal R=[1,b]\times\{0\}\), \(b>1\). In this example
\(b\) denotes the right endpoint. Set \(b_*=17+3\sqrt{39}\).
All mixtures are stable for \(b<b_*\). At \(b=b_*\) a unique
mixture of the two endpoints has an imaginary pair. For \(b>b_*\)
some mixture of those endpoints has a zero in the open right
half-plane.
\end{example}
\begin{proof}
Put \(P_b=J_{3,b,0}\) and \(H=b^2-14b-48\). By \eqref{eq:exp},
\[
 48P_b(z)=120z^3+120(b+3)z^2+
 (48b^2+288b+360)z+8b^3+72b^2+184b+120 .
\]
Taking \(P_-=P_b,\ P_+=P_1\), we obtain
\begin{align*}
 K_{\mathcal R}(x)&=\frac{b-1}{12}\,K(x),\\
 K(x)&=75x^2-5Hx+29b^2+194b+285,\\
 12K(x)&=(30x-H)^2-(b^2-34b-62)(b^2+6b+18).
\end{align*}
The first factor in the product on the last line changes sign
at \(b_*\), and \(H>0\) for \(b\ge b_*\). The three cases now
follow from Theorem~\ref{th:fixed}. At equality put
\[
 x_*=\frac{59}{5}+2\sqrt{39},\qquad c=\frac{31+5\sqrt{39}}{2}.
\]
Direct multiplication gives
\[
 P_{b_*}(z)+cP_1(z)=
 \tfrac52(z^2+x_*)\big((1+c)z+b_*+3+4c\big).
\]
The only possible positive frequency is \(\sqrt{x_*}\), since
\(K\) has just one distinct root. The two nonzero opposite values
determine the ratio of the weights uniquely. Normalization divides
the displayed polynomial by \(1+c\).
\end{proof}


\section{Root intervals and interlacing}\label{sec:roots}

We first give a short route to the original interlacing question,
independent of Sections~\ref{sec:motion} and~\ref{sec:rectangle} for a
single Jacobi polynomial. Set \(h=\lfloor n/2\rfloor\) and
\(s=\lfloor(n-1)/2\rfloor\).

\begin{lemma}\label{lem:HB}
Suppose that \(P\) is a real Hurwitz stable polynomial of degree
\(n\ge2\), with positive leading coefficient and \(P(-1)>0\).
Write
\begin{equation}\label{eq:XY}
 P(z)=X_P(t)+(1+z)Y_P(t),\qquad t=1-z^2 .
\end{equation}
For every \(\sigma\ge0\) the polynomials
\(X_P^\sigma=X_P+\sigma Y_P\) and \(Y_P\) have respectively \(h,s\)
simple positive roots. Listed in increasing order they strictly
alternate, beginning with a root of \(X_P^\sigma\). Only this first
root can be at or below one.
\end{lemma}
\begin{proof}
Taking even and odd parts gives \eqref{eq:XY} uniquely, with degree
bounds \(h,s\). Both polynomials are positive at zero, as
\(X_P(0)=P(-1)\) and \(2Y_P(0)=P(1)-P(-1)>0\).
Indeed, factoring \(P\) over the reals shows that all its
coefficients are positive.

The root argument in Lemma~\ref{lem:speed} shows that the continuous
argument of \(P(\ii y)\) increases strictly from zero to \(n\pi/2\)
as \(y\) increases from zero to infinity. At its levels \(j\pi\),
\(1\le j\le s\), the values \(t_j=1+y_j^2\) give all the roots of
\(Y_P\), since \(\im P(\ii y)=yY_P(1+y^2)\). At these points
\(X_P^\sigma(t_j)=(-1)^j\lvert P(\ii y_j)\rvert\).
Thus each gap in \(0,t_1,\ldots,t_s\) contains a root of \(X_P^\sigma\).
For odd \(n\) this gives \(s=h\) roots. For even \(n\) the sign at
positive infinity is \((-1)^h\) by the leading coefficient of \(P\).
This gives one further root to the right, also when \(s=0\).
The degree bounds give simplicity.
\end{proof}

In the notation of \cite{ZHM}, \(X_P(t)=M_n(-t)\) and
\(Y_P(t)=N_n(-t)\) for \(P=J_{n,a,\lambda}\). With \(S_P,T_P\)
defined in the introduction, put
\(S_P^\sigma=S_P+\tfrac{\sigma}2(1+x)T_P\). Substitution gives
\begin{equation}\label{eq:lift}
 S_P^\sigma(x)=(1+x)^n X_P^\sigma\!\left(\frac{4x}{(1+x)^2}\right),
 \qquad
 T_P(x)=2(1+x)^{n-1}Y_P\!\left(\frac{4x}{(1+x)^2}\right).
\end{equation}
On the open upper unit semicircle \(x=e^{2\ii\theta}\),
\(t=\sec^2\theta\) increases from one to infinity. Discarding at
most the first root in Lemma~\ref{lem:HB} preserves strict
alternation. This proves Corollary~\ref{cor:circle}, including the
extension to \(S_P^\sigma\), since all convex combinations in
Theorem~\ref{th:fixed} under condition~(iii) satisfy \(P(-1)>0\)
and are stable. Lemma~\ref{lem:energy} covers a single point. Also, every zero of \(F_P\) lies in the open
unit disk, by \(x=(1+z)/(1-z)\) and \(F_P(-1)\ne0\).

\subsection{Disjoint intervals for each root index}

For either \(G_P=X_P^\sigma\) with fixed \(\sigma\ge0\), or
\(G_P=Y_P\), denote its roots in increasing order by \(r_j(P)\).
All statements about an index apply only when that root exists.

\begin{theorem}\label{th:intervals}
For \(P=J_{n,a,\lambda}\), each \(r_j(P)\) increases strictly with
\(a\) and decreases strictly with \(\lambda\).
Fix a rectangle with \(u+v>0\) and \(K_{\mathcal R}(x)>0\) for
all \(x>0\). Every mixture \(R\) on this rectangle satisfies
\begin{equation}\label{eq:intervals}
 r_j(P_+)\le r_j(R)\le r_j(P_-)< r_{j+1}(P_+)
\end{equation}
with the corners of Theorem~\ref{th:fixed}. Omit the last comparison
for the largest root. In particular \eqref{eq:intervals} holds
uniformly for \(u\le2\), \(v\le4\).
For each fixed \(\sigma\ge0\) and any \(u>2\) or \(v>4\), there
are a degree and a rectangle of the given widths admitting a
two-member mixture \(R\) for which both \(X_R^\sigma\) and \(Y_R\)
have nonreal roots.

Moreover, if \(Q=J_{n+1,a,\lambda}\), the roots of \(G_Q\) and
\(G_P\) strictly alternate, starting with a root of \(G_Q\).
\end{theorem}

\begin{proof}
\emph{A sign criterion.}
For any two real polynomials, \eqref{eq:K} gives
\begin{equation}\label{eq:wedge}
 [P,Q]=X_P^\sigma Y_Q-Y_P X_Q^\sigma .
\end{equation}
Take \(P,Q\) satisfying Lemma~\ref{lem:HB}, with
\(\deg Q\) equal to \(\deg P\) or \(\deg P+1\).
At a root \(r_j(P)\) of \(X_P^\sigma\), the sign of \(Y_P\)
is \((-1)^{j-1}\), whereas at the \(j\)-th root of \(Y_P\) the
sign of \(X_P^\sigma\) is \((-1)^j\). Thus if \([P,Q]>0\) on
\(t>0\), the sign of \(G_Q(r_j(P))\) is \((-1)^j\) in both cases.
There is a root of \(G_Q\) in every gap of
\(0,r_1(P),r_2(P),\ldots\). If \(\deg G_Q=\deg G_P+1\), the
sign at infinity yields the remaining root. This proves the strict
alternation criterion for both degree patterns.

\emph{Parameter dependence.}
For a parameter \(\xi\) the same identity with \(Q=\partial_\xi P\)
shows by implicit differentiation that the sign of
\(\partial_\xi r_j(P)\) is opposite to that of
\([P,\partial_\xi P](r_j(P))\), since the derivative of \(G_P\)
there has sign \((-1)^j\). For \(t>1\) the bracket is positive
for \(\xi=\lambda\) and negative for \(\xi=a\) by \eqref{eq:signs}.
For \(0<t<1\) take \(z=\sqrt{1-t}\). Both \(P(z)\) and \(P(-z)\)
are positive. The sign of the bracket is the sign of
\[
 \partial_\xi\log P(z)-\partial_\xi\log P(-z).
\]
With weights proportional to \(p_k(1+z)^k\), the logarithmic
derivative is the mean of \(\partial_\xi\log p_k\). By
\eqref{eq:exp} these numbers strictly increase with \(k\) for
\(\lambda\) and strictly decrease for \(a\). The covariance argument
of Section~\ref{sec:motion} gives the stated signs. At \(t=1\)
one has explicitly
\[
 [P,\partial_\xi P](1)=P(0)^2\,\partial_\xi
 \frac{P'(0)}{P(0)}
 =P(0)^2\Cov(k,\partial_\xi\log p_k)
\]
with weights proportional to \(p_k\), hence the same strict signs.

\emph{Separation of the intervals.}
For \(t>1\), \([P_-,P_+](t)>0\) by the hypothesis on
\(K_{\mathcal R}\). For \(0<t<1\), integrate the comparisons just
proved for \(\log(P(z)/P(-z))\) from \(P_-\) to \(P_+\), first
decreasing \(a\) and then increasing \(\lambda\). The ratio strictly
increases, giving the same positive bracket. At \(t=1\) use the
strict increase of \(P'(0)/P(0)\) along this path. Thus the sign
criterion applies on all \(t>0\), proving
\(r_j(P_-)<r_{j+1}(P_+)\).
Monotonicity puts the \(j\)-th root of each summand in
\([r_j(P_+),r_j(P_-)]\). At the left and right endpoints the
summands have weak signs \((-1)^{j-1}\) and \((-1)^j\),
respectively. Linearity gives a root of \(G_R\) in each interval.
The intervals are disjoint and exhaust its degree.

\emph{Sharpness of the uniform bounds.}
Use the disk and \(c>0\) from the necessity proof
of Theorem~\ref{th:rectangle}. In the horizontal case put \(\zeta=z\).
In the vertical case take \(\zeta=az/n\) and let \(a\to\infty\)
first at fixed \(n\). With \(P,Q\) in the order used for
\(R_1,R_2\) in that proof, put \(R=P+cQ\), \(t=1-\zeta^2\).
The limits in Lemmas~\ref{lem:large} and~\ref{lem:bessel} give,
uniformly on the disk,
\begin{align*}
 \frac{2\zeta Y_R(t)}{Q(\zeta)}
 &=\frac{R(\zeta)-R(-\zeta)}{Q(\zeta)}
 \longrightarrow R_i(z)+c,\\
 \frac{2 X_R^\sigma(t)}{Q(\zeta)}
 &=\frac{R(\zeta)+R(-\zeta)}{Q(\zeta)}
    +\frac{\sigma-1}{\zeta}\frac{2\zeta Y_R(t)}{Q(\zeta)}
 \longrightarrow \chi_i(z)(R_i(z)+c),
\end{align*}
where \(\chi_1=1+(\sigma-1)/z\) and \(\chi_2=1\).
Indeed,
\[
 \frac{R(-\zeta)}{Q(\zeta)}
 =\frac{P(-\zeta)}{P(\zeta)}\frac{P(\zeta)}{Q(\zeta)}
   +c\frac{Q(-\zeta)}{Q(\zeta)}\longrightarrow0.
\]
In the vertical case each ratio first converges to its Bessel
counterpart by \eqref{eq:bessel}, and \(1/\zeta\to0\). The factors
\(\chi_i\) are nonzero on the disk. Choose \(n\) large and, in
the vertical case, then choose \(a\) large enough that both errors
on the boundary are smaller than the corresponding limiting moduli.
Rouch\'e's theorem gives a zero of each expression inside. The corresponding \(t\) is nonreal since the disk
is in the open first quadrant. Dividing \(R\) by \(1+c\)
does not change either zero set.

\emph{Consecutive degrees.}
Put \(Q=J_{n+1,a,\lambda}\) and
\(g=(n+1+b)/(2b)\). Direct coefficient comparison in \eqref{eq:exp}
yields
\[
 (n+1)Q=(n+a+gb(1+z))P
             +(1+z)\big(g(1+z)-1\big)P' .
\]
This extends the recurrence in \cite[Eq.~(9)]{ZHM} at \(\lambda=0\).
Using \eqref{eq:W} gives
\[
 (n+1)[P,Q]=g(bU+tU')+(2g-1)(W-U') .
\]
All coefficients of \(W-U'\) through degree \(n-1\) are positive
by \eqref{eq:weights}, and \(2g-1=(n+1)/b>0\).
The alternation criterion completes the proof.
\end{proof}

\begin{example}\label{ex:five}
Two examples in degree five illustrate the loss of real roots.
For \(R=cJ_{5,a,\lambda}+J_{5,a',\lambda'}\), Table~\ref{tab:five}
gives the coefficients of \(X_R(1-w)\) and \(Y_R(1-w)\), in
ascending powers of \(w\), up to positive scalar factors.
They follow by separating the even and odd powers of \(z\)
in \eqref{eq:exp}, with \(w=z^2\). All four discriminants are
negative. In particular \(\im R(\ii y)=yY_R(1+y^2)>0\) for
\(y>0\). The continuous argument stays in \((0,\pi)\) and tends
to \(\pi/2\), since \(R\) has degree five and positive leading
coefficient. The phase count in the proof of Lemma~\ref{lem:speed}
gives exactly two zeros in the open right half-plane in each case.
\end{example}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}cccll@{}}
\toprule
\((a,\lambda)\)&\((a',\lambda')\)& \(c\) & \(X_R(1-w)\) & \(Y_R(1-w)\)\\
\midrule
\((3,0)\)&\((29,0)\)& 25 & \(20665,3563,168\) & \(5997,322,7\)\\
\((40,-1)\)&\((40,42)\)& 300 & \(1003543,79120,3345\) & \(373359,17590,219\)\\
\bottomrule
\end{tabular}
\caption{Primitive coefficient triples for two mixtures outside
the uniform bounds, first horizontal and then vertical.}\label{tab:five}
\end{table}


\section{When the first pair reaches the circle}\label{sec:edge}

We now identify the first root in Lemma~\ref{lem:HB}. From
\eqref{eq:XY} one has
\begin{equation}\label{eq:q}
 X_P^\sigma(1)=P(0)-(1-\sigma)P'(0),\qquad
 q=\frac{P'(0)}{P(0)}=\frac{\sum_{k=0}^n k p_k}{\sum_{k=0}^n p_k}
 \quad(P=J_{n,a,\lambda}).
\end{equation}
As \(a\) increases from zero to infinity, \(q\) decreases strictly
from \(n\) to zero by \eqref{eq:exp} and the covariance argument in
Theorem~\ref{th:intervals}. Also \(q\) increases strictly with
\(\lambda\). If \(0\le\sigma<1-1/n\) the transition therefore
occurs exactly once, at \(q=1/(1-\sigma)\). For
\(\sigma\ge1-1/n\) the first root always exceeds one.

For \(\sigma=0\) denote the transition by \(a_*(n,\lambda)\).
Table~\ref{tab:counts} uses the increasing angle on the open upper
semicircle, starting at \(1\). The last column applies to nonempty
lists.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lcccc@{}}
\toprule
Parameter & First \(X_P\)-root & \(\#T_P\) & \(\#S_P\) & First on the arc\\
\midrule
\(a<a_*\) & \((0,1)\) & \(s\) & \(h-1\) & \(T_P\)\\
\(a=a_*\) & \(1\) & \(s\) & \(h-1\) & \(T_P\)\\
\(a>a_*\) & \((1,\infty)\) & \(s\) & \(h\) & \(S_P\)\\
\bottomrule
\end{tabular}
\caption{Numbers of zeros and initial order on the open upper
unit semicircle for a single Jacobi polynomial.}\label{tab:counts}
\end{table}

The sign at \(t=1\) locates the first root since the second
one, when present, exceeds one. By \eqref{eq:lift}, \(0<t<1\) gives
a positive reciprocal pair, \(t=1\) a double root at \(x=1\), and
\(t>1\) a conjugate pair on the circle. At \(x=-1\) there is a
simple root of \(S_P\) for odd \(n\), and of \(T_P\) for even \(n\).
This follows by comparing the degrees in \eqref{eq:lift}. All roots
of \(T_P\) lie on the circle. Figure~\ref{fig:arc} shows how the
counterclockwise order from \(1\) changes from \(T,S\) to \(S,T,S\)
in degree four.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\foreach \p/\param/\th/\ph in {0/{1/2}/99.68997/128.55956,
                                1/{a_*}/144.68240/160.93366,
                                2/{8}/149.21125/163.62866}{
 \begin{scope}[xshift={\p*4.85cm}]
 \draw[black!40,thin] (-1.96,0)--(1.96,0);
 \draw[black!75,line width=.75pt] (1.70,0) arc (0:180:1.70);
 \node[below,inner sep=3pt] at (-1.70,0) {$-1$};
 \node[below,inner sep=3pt] at (1.70,0) {$1$};
 \node[below,inner sep=3pt] at (0,0) {$a=\param$};
 \draw[black,line width=.8pt,fill=white] (\th:1.70) ++(0,.103) -- ++(.103,-.103) -- ++(-.103,-.103) -- ++(-.103,.103) -- cycle;
 \node at (\th:2.04) {$T$};
 \fill[black] (\ph:1.70) circle (2.45pt);
 \node at (\ph:2.04) {$S$};
 \end{scope}
}
\begin{scope}[xshift=4.85cm]
 \draw[black,fill=white,line width=.65pt] (1.70,0) circle (4.05pt);
 \fill[black] (1.70,0) circle (2.2pt);
 \node at (1.88,.35) {$S$};
\end{scope}
\begin{scope}[xshift=9.7cm]
 \fill[black] (72.06487:1.70) circle (2.45pt);
 \node at (72.06487:2.04) {$S$};
\end{scope}
\end{tikzpicture}
\caption{Zeros of \(S_P\) (dots) and \(T_P\) (diamonds) for
\(n=4,\lambda=0\), calculated from \eqref{eq:XY} and
\eqref{eq:lift}. The ring marks the double root at \(1\), excluded
from the open arc. Plotting code generated with OpenAI Codex.}
\label{fig:arc}
\end{figure}

\subsection{The boundary as a rank-one perturbation}

Put \(B=2n+\lambda\), \(e=(1,0,\ldots,0)^{\mathsf T}\), and let
\(H\) be the real symmetric tridiagonal matrix of order \(n\)
with zero diagonal and \(H_{j-1,j}=H_{j,j-1}=\sqrt{L_j}\)
for \(1\le j<n\), using indices from zero.

\begin{theorem}\label{th:threshold}
For \(0\le\sigma<1-1/n\) the transition in \eqref{eq:q} occurs at
\[
 a=\frac{\lambda_{\max}(H+(1-\sigma)L ee^{\mathsf T})-B}{2}.
\]
For \(\sigma=0\), set \(A_*=B+2a_*(n,\lambda)\). Then
\(L<A_*<L+1\), and for \(n\ge3\),
\begin{equation}\label{eq:tight}
 0<L+1-\frac dL-A_*<\frac{2d+3}{L^2}.
\end{equation}
The threshold \(a_*(n,\lambda)\) increases strictly in each variable.
\end{theorem}
\begin{proof}
Let \(K_j\) be the trailing principal determinant of \(AI-H\)
starting at row \(j\), with \(K_n=1\). Expanding gives
\(K_{n-1}=A\) and \(K_j=AK_{j+1}-L_{j+1}K_{j+2}\) for \(j<n-1\).
Equation \eqref{eq:chain} at zero yields
\(K_j=(\prod_{\ell=j}^{n-1}L_\ell) f_j(0)/f_n(0)\).
As \(f_n(0)=2^{-n}(b)_n\), changing the first diagonal entry gives
\[
 \det(AI-H-(1-\sigma)L ee^{\mathsf T})
 =2^n n!\big(P(0)-(1-\sigma)P'(0)\big).
\]
There is exactly one zero above \(B\) by \eqref{eq:q}, so it is
the largest eigenvalue of \(H+(1-\sigma)L ee^{\mathsf T}\).

For \(\sigma=0\) write \(b_j=f_{j+1}(0)/f_j(0)\) for \(0\le j\le n\).
We have \(b_n=0\) and, by \eqref{eq:chain},
\[
 b_j=\frac{L_j}{A-b_{j+1}}>0\quad(0\le j<n).
\]
All denominators are positive. Since \(L_j-L_{j+1}=d+2j>0\),
backward induction yields \(b_0>b_1>\cdots>b_n\). At \(b_0=1\)
we have \(A_*=L+b_1\), so \(L<A_*<L+1\).
If \(n\ge3\), put \(\delta=b_1-b_2\). Then
\[
 b_1=\frac{L-d}{L+\delta},\qquad
 0<\delta<1-b_2=\frac{2(d+1)+b_1-b_3}{L+b_1-b_3}<\frac{2d+3}{L}.
\]
This proves \eqref{eq:tight} since
\(1-d/L-b_1=(L-d)\delta/[L(L+\delta)]\).
An increment of one in \(n\) increases \(L\) by \(2n+d\) and
\(B\) by two. The enclosure of length one proves strict increase
of \(a_*\) in \(n\). The other monotonicity follows from \eqref{eq:q}.
\end{proof}

\begin{remark}[Krawtchouk normalization]
The underlying tridiagonal recurrence is classical. For
\(p=(1+z)/2\), writing \(\mathcal K_n\) for the Krawtchouk polynomial,
\[
 P(z)=[w^n](1+(p-1)w)^{-a}(1+pw)^{B+a}
   =\binom Bn p^n\mathcal K_n(-a;p,B)
\]
by \cite[18.5.8, 18.20.6, 18.23.3]{DLMF}. In fact, expansion of
\((1+pw)^B(1-w/(1+pw))^{-a}\) gives the finite coefficient
\(\sum_{j=0}^n (a)_j\binom{B-j}{n-j}p^{n-j}/j!\), valid also for
nonintegral \(B>2n-2\). This also defines the scaled expression
at \(p=0\). At \(z=0\), \(p=1/2\) and
\[
 K_{n-k}=k!\binom Bk\mathcal K_k(-a;1/2,B).
\]
Indeed the scaled recurrence \cite[18.22.2 and Table 18.22.1]{DLMF}
has adjacent product \(k(B-k+1)=L_{n-k}\).
\end{remark}

\begin{corollary}\label{cor:four}
The counts and initial order in the proof of \cite[Theorem 3]{ZHM}
hold simultaneously for every \(n\ge4\) exactly when
\(0<a\le a_*(4,\lambda)\). To retain also the root in \((-1,0)\)
of \(M_n\) in \cite[Corollary 5]{ZHM} for every \(n\ge4\),
the upper inequality must be strict. For the range \(n\ge3\)
of that corollary, the corresponding condition is
\(0<a<a_*(3,\lambda)\). At \(\lambda=0\) the degree-four boundary
is the unique positive root of
\[
 a^4+6a^3-34a^2-249a-315=0,\qquad
 6.4453667<a_*(4,0)<6.4453668 .
\]
\end{corollary}
\begin{proof}
Use Theorem~\ref{th:threshold} and Table~\ref{tab:counts}.
The polynomial displayed is \(24(P(0)-P'(0))\) by \eqref{eq:exp}.
Its signs at the two rational endpoints are negative and positive.
\end{proof}


\subsection{A two-sided limit at the transition}

Theorem~\ref{th:threshold} implies \(a_*(n,\lambda)/n^2\to1/2\)
at fixed \(\lambda\). The first root has a common local law on
both sides of this boundary.

\begin{proposition}\label{prop:limit}
Fix \(\lambda>-2\). Let \(r_1\) be the smallest root of \(X_P\)
at \(a=a_n\), where \(a_n/n^2\to1/2\) and
\(a_n\ne a_*(n,\lambda)\). Then
\begin{equation}\label{eq:limit}
 \frac{n^2(r_1-1)}{a_n-a_*(n,\lambda)}\longrightarrow 6 .
\end{equation}
If \(a_n>a_*(n,\lambda)\), the argument of the new upper semicircle
root of \(S_P\) is asymptotic to
\(2\sqrt{6(a_n-a_*(n,\lambda))}/n\).
\end{proposition}
\begin{proof}
Set \(a=cn^2\). For \(c\) in a small complex disk about \(1/2\),
\eqref{eq:exp} gives
\[
 \frac{p_k}{p_0}=\frac1{k!}\prod_{j=0}^{k-1}
 \frac{(n-j)(n+\lambda+1+j)}{2(cn^2+n-1-j)}.
\]
The factors are uniformly bounded for \(0\le j<n\), and each tends
to \(1/(2c)\) for fixed \(j\). Hence \(P(z)/p_0\) converges locally
uniformly in \(z,c\) to \(\exp((1+z)/(2c))\), by comparison with
the exponential series. With \(z^2=1-t\), taking even and odd parts
as in \eqref{eq:XY} gives locally uniform convergence of
\(H_n(t,c)=X_P(t)/p_0\) near \((1,1/2)\) to
\[
 H(t,c)=e^{1/(2c)}
 \left(\cosh\frac{z}{2c}-\frac{\sinh(z/(2c))}{z}\right).
\]
The singularity at \(z=0\) is removable and the expression is even.
Cauchy's formula gives convergence of both first derivatives. At
\((1,1/2)\) we have \(H=0\), \(H_t=-e/3\) and \(H_c=2e\).

On a small real rectangle about this point \(H_n\) is therefore
strictly decreasing in \(t\) for large \(n\). On the two vertical
sides with fixed \(t\) it has opposite signs, after shrinking the
\(c\)-interval. Its unique nearby zero is the first root, since
at \(c=a_*/n^2\) it equals one and roots remain simple.
Implicit differentiation gives derivative \(-H_{n,c}/H_{n,t}\)
with respect to \(c\), tending to six as \(n\to\infty\) and \(c\to1/2\).
The mean value theorem gives \eqref{eq:limit}, even for sequences
arbitrarily close to the transition. The angle follows from
\(r_1-1=\tan^2\theta\) and \(x=e^{2\ii\theta}\).
\end{proof}

\section{Sharp range of the stronger phase inequalities}\label{sec:phase}

The two signs in \cite[Lemma 1]{ZHM} are
\begin{equation}\label{eq:strong}
 \im\big((1-\ii y)^n P(\ii y)\big)<0,\qquad
 \re\big((1-\ii y)^{n+1}P(\ii y)\big)>0\qquad(y>0).
\end{equation}
They imply finer angular bounds than interlacing alone. Define
\[
 \aend=1+\frac{\lambda}{2n},\quad
 B_a(y^2)=\re\big((1-\ii y)^{n+1}P(\ii y)\big).
\]
The even polynomial on the right defines \(B_a(v)\) in \(v=y^2\).

\begin{theorem}\label{th:phase}
Let \(n\ge2\). If \(\lambda\ge0\), the signs \eqref{eq:strong} hold for
every \(y>0\) precisely for \(0<a\le\aend\). If \(-2<\lambda<0\), there
is a unique \(\ap\in(0,\aend)\) such that \(B_{\ap}\) is nonnegative on
\([0,\infty)\) and has a positive zero. This zero is unique and double.
The signs hold for every \(y>0\) precisely for \(0<a<\ap\).
Equivalently, \(\ap\) is the least positive \(a\) for which
\(B_a(v)=B_a'(v)=0\) at some \(v>0\).
\end{theorem}
\begin{proof}
Put
\[
 g_a(\theta)=\frac\pi2+\Phi(\theta)-(n+1)\theta,\qquad
 0\le\theta\le\pi/2.
\]
It starts at \(\pi/2\), ends at zero, and is strictly below
\(\pi/2-\theta\) in the interior by \eqref{eq:signs} and the identity \(\Phi=n\theta\) at \(a=0\). The second sign
in \eqref{eq:strong} is equivalent to \(\sin g_a>0\), hence, by
continuity from zero angle, to \(g_a>0\) throughout the interior.
Under this condition \(\theta-\pi/2<\Phi-n\theta<0\), which also
gives the first sign.

By \eqref{eq:angle} the derivative \(g_a'\) has the sign of
\begin{equation}\label{eq:V}
 V_a(t)=-(n+1)c_0+
  \sum_{k=1}^n\left(\frac{Ak}{2k+\lambda}-(n+1)\right)c_k t^k,
 \qquad t=\sec^2\theta .
\end{equation}
The derivative at the right endpoint is \(nA/(2n+\lambda)-(n+1)\), positive when \(a>\aend\),
forcing \(g_a<0\) just to its left. For \(\lambda\ge0\) and
\(a\le\aend\), all parenthesized factors are nonpositive, since
\(k/(2k+\lambda)\) is nondecreasing. The negative constant term
then gives \(g_a'<0\) throughout, proving the first assertion.

Now assume \(-2<\lambda<0\). The parenthesized factors strictly decrease
with \(k\). At \(a=\aend\) the last is zero and the penultimate one
is positive. Thus \(g_a\) is negative just before the right endpoint.
At \(a=0\), instead, \(g_0'=-1\). Formula~\eqref{eq:angle} is jointly
continuous even at the endpoints for \(0\le a\le\aend\), as seen by
dividing numerator and denominator by \(t^n\) and using \(c_n=p_n^2>0\).
Small positive \(a\) therefore give \(g_a'<0\) everywhere.

Let \(\ap\) be the greatest \(a\in[0,\aend]\) for which
\(g_a\ge0\) on the closed interval. This set is closed by continuity,
and \(0<\ap<\aend\). At \(\ap\) some interior value must be zero.
Otherwise positivity near zero angle, the strictly negative derivative
at \(\pi/2\), and compactness of the intervening interval would allow
an increase in \(a\). Strict decrease of \(g_a\) in \(a\) at every
interior point, by \eqref{eq:signs}, proves the claimed range.

At \(\ap\), the coefficients in \eqref{eq:V}, in ascending order and
ignoring zeros, have at most two sign changes, starting and ending
negative. By Descartes' rule \(V_{\ap}\) has at most two positive roots
counted with multiplicity. An interior zero of \(g_{\ap}\) is a
minimum. There must also be a later interior maximum, since the
function is positive immediately before \(\pi/2\) and vanishes there.
Thus these are the only stationary points in the open interval and
both are simple zeros of the derivative. The minimum is unique
and quadratic. Multiplication by the positive modulus in
\eqref{eq:strong} and the change \(v=\tan^2\theta\) preserve this
multiplicity for \(B_{\ap}\). Larger \(a\) give some negative \(g_a\)
and therefore a negative \(B_a\) somewhere by continuity. Smaller
positive \(a\) give \(B_a>0\). This proves both characterizations.
\end{proof}

\begin{corollary}
For fixed \(n\) the boundary \(\ap\) is real analytic and strictly
increasing in \(\lambda\) on \((-2,0)\).
\end{corollary}
\begin{proof}
At the interior minimum solve \(g_a=\partial_\theta g_a=0\) for
\(a,\theta\). Its Jacobian is nonsingular since
\(\partial_a g_a<0\) and \(\partial_\theta^2 g_a>0\).
The implicit function theorem applies since the phase is locally
real analytic. The nearby solution remains a minimum with value
zero and is nonnegative globally, using the same compactness and
endpoint argument as above. Hence it gives the boundary. Its slope
is \(-\partial_\lambda\Phi/\partial_a\Phi>0\) by \eqref{eq:signs}.
\end{proof}

\begin{example}
For \(n=4,\lambda=-1\) the coefficient of \(v^4\) in \(B_a(v)\)
is \((105-120a)/48\). At \(a=6/7<7/8=\aend\) this is positive,
yet direct substitution gives
\[
 B_{6/7}(4)=-256245/38416 .
\]
Thus the leading coefficient alone misses the failure of the second
inequality, while interlacing continues by Corollary~\ref{cor:circle}.
\end{example}

\section*{Verification and use of AI}
The proofs are given in the text. The ancillary directory provides
reproducible exact arithmetic checks for the examples, including
the disk in Example~\ref{ex:disk} and the cubic boundary in
Example~\ref{ex:cubic}. A script implements Theorem~\ref{th:fixed}
by isolating real roots over the rationals. A separate Routh calculation starts
from the Jacobi binomial sum. The Lean~4 modules verify single-polynomial
stability for a recursive form of \eqref{eq:exp}, the finite estimate
\eqref{eq:need}, the algebra of \eqref{eq:corner} under the indicated
identities, a planar separation lemma and the cubic sign calculation.
The two main theorems as a whole and their analytic ingredients
have not been formalized.

Mingon Kim set the research objective and requested an assessment
and revision for possible publication. OpenAI Codex (based on
GPT-6, accessed through the Codex application on 27 and 30 December
2026 UTC) selected the specific problem, searched the literature,
developed the statements and proofs, wrote and executed the
verification code, prepared the tables and plotting code, and
drafted and revised the manuscript. Inputs included the research
brief, the earlier draft and review, and public mathematical
sources, in particular \cite{ZHM} and \cite{DLMF}. The ancillary files contain the verification code and logs.


\contact

\begin{thebibliography}{99}
\small\raggedright
\bibitem{BHL}
A.~C. Bartlett, C.~V. Hollot and H. Lin,
Root locations of an entire polytope of polynomials: it suffices to
check the edges, \emph{Math. Control Signals Systems} \textbf{1}
(1988), 61--71. \href{https://doi.org/10.1007/BF02551236}{doi:10.1007/BF02551236}.
\bibitem{BM}
G. Boros and V.~H. Moll, A sequence of unimodal polynomials,
\emph{J. Math. Anal. Appl.} \textbf{237} (1999), 272--287.
\href{https://doi.org/10.1006/jmaa.1999.6479}{doi:10.1006/jmaa.1999.6479}.
\bibitem{BS}
P. Br\"and\'en and L. Solus, Symmetric decompositions and real-rootedness,
\emph{Int. Math. Res. Not. IMRN} \textbf{2021} (2021), 7764--7798.
\href{https://doi.org/10.1093/imrn/rnz059}{doi:10.1093/imrn/rnz059}.
\bibitem{BSV}
M.~G. de Bruin, E.~B. Saff and R.~S. Varga,
On the zeros of generalized Bessel polynomials. I,
\emph{Nederl. Akad. Wetensch. Indag. Math.} \textbf{43} (1981), 1--13.
\href{https://doi.org/10.1016/1385-7258(81)90013-5}{doi:10.1016/1385-7258(81)90013-5}.
\bibitem{CC}
M. Charalambides and G. Csord\'as,
The distribution of zeros of a class of Jacobi polynomials,
\emph{Proc. Amer. Math. Soc.} \textbf{138} (2010), 4345--4357.
\href{https://doi.org/10.1090/S0002-9939-2010-10436-7}{doi:10.1090/S0002-9939-2010-10436-7}.
\bibitem{DJM}
K. Driver, K. Jordaan and N. Mbuyi,
Interlacing of the zeros of Jacobi polynomials with different parameters,
\emph{Numer. Algorithms} \textbf{49} (2008), 143--152.
\href{https://doi.org/10.1007/s11075-008-9162-2}{doi:10.1007/s11075-008-9162-2}.
\bibitem{DJM09}
K. Driver, K. Jordaan and N. Mbuyi,
On the interlacing of zeros of linear combinations of Jacobi polynomials
from different sequences, \emph{Quaest. Math.} \textbf{32} (2009), 47--54.
\href{https://doi.org/10.2989/QM.2009.32.1.5.707}{doi:10.2989/QM.2009.32.1.5.707}.
\bibitem{LT}
J.~L. L\'opez and N.~M. Temme,
Large degree asymptotics of generalized Bessel polynomials,
\emph{J. Math. Anal. Appl.} \textbf{377} (2011), 30--42.
\href{https://doi.org/10.1016/j.jmaa.2010.10.030}{doi:10.1016/j.jmaa.2010.10.030}.
\bibitem{LSM}
J. Lopez Santander, K.~D.~T.-R. McLaughlin and V.~H. Moll,
Asymptotics and zeros of a special family of Jacobi polynomials,
\emph{Constr. Approx.} \textbf{64} (2026), 617--657.
\href{https://doi.org/10.1007/s00365-026-09739-6}{doi:10.1007/s00365-026-09739-6}.
Preprint \href{https://arxiv.org/abs/2503.15735}{arXiv:2503.15735}.
\bibitem{MSS}
A.~W. Marcus, D.~A. Spielman and N. Srivastava,
Interlacing families I: Bipartite Ramanujan graphs of all degrees,
\emph{Ann. of Math. (2)} \textbf{182} (2015), 307--325.
\href{https://doi.org/10.4007/annals.2015.182.1.7}{doi:10.4007/annals.2015.182.1.7}.
\bibitem{DLMF}
F.~W.~J. Olver et al., eds., \emph{NIST Digital Library of Mathematical
Functions}, \href{https://dlmf.nist.gov/18}{Chapter 18, Orthogonal
Polynomials}, Sections 18.5, 18.8, 18.9, 18.20, 18.22, 18.23 and 18.34.
\bibitem{ZHM}
Z.-H. Zhang, X.-Y. Huang and S.-M. Ma,
Alternating \(\gamma\)-positivity and unit-circle interlacing for
Cayley transforms of Jacobi polynomials,
\href{https://arxiv.org/abs/2612.35781v1}{arXiv:2612.35781v1} (2026).
\end{thebibliography}
\end{document}